\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[width=154mm,top=26mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{HTML}{144E66}
\definecolor{slate}{HTML}{466173}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
 bookmarksnumbered=true,bookmarksdepth=2,pdfdisplaydoctitle=true,
 pdftitle={Zero-cycles, Euler characteristics and hypersurface indices over function fields of curves over the algebraic closure of a finite field},
 pdfauthor={Ziqian Wang},pdflang={en}]{hyperref}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\EE}{\mathcal E}
\newcommand{\XX}{\mathcal X}
\newcommand{\YY}{\mathcal Y}
\newcommand{\FF}{\overline{\F}_p}
\newcommand{\Zl}{\Z_\ell}
\newcommand{\Ql}{\Q_\ell}
\newcommand{\tate}{\mathrm{(T)}}
\newcommand{\fr}{\mathrm{Fr}}
\newcommand{\free}{\mathrm{free}}
\newcommand{\et}{\mathrm{\acute et}}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\CH}{CH}

\DeclareMathOperator{\elw}{elw}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\td}{td}
\DeclareMathOperator{\cl}{cl}

\DeclareMathOperator{\rk}{rk}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\oaipath}{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2}
\makeatletter
\def\ps@paper{\def\@oddhead{\small\color{slate}\itshape
 Zero-cycles and hypersurface indices\hfil\normalfont\small Ziqian Wang}%
 \let\@evenhead\@oddhead\def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{slate}\small RESEARCH PREPRINT\quad$\cdot$\quad 20 DECEMBER 2026\par}
\vspace{5mm}
{\LARGE\bfseries Zero-cycles, Euler characteristics and\\[2mm]
hypersurface indices over \(\FF(C)\)\par}
\vspace{5mm}
{\large\href{https://orcid.org/0009-0008-0082-2502}{Ziqian Wang}}\par
\vspace{1mm}
{\small Xiamen University}
\end{center}
\begin{abstract}
Let $K$ be the function field of a curve over $\overline{\mathbf F}_p$. Using the divisor Tate theorem for surfaces over finite fields, we show that the index of a smooth projective geometrically connected $K$-variety with $H^1(\mathcal O)=H^2(\mathcal O)=0$ agrees away from $p$ with every Esnault--Levine--Wittenberg index. A more general criterion computes the index at $\ell\ne p$ from the fibre class on any smooth projective alteration of degree prime to $\ell$. The proof uses a correspondence on a single alteration and a transfer in $K$-theory. A single Kummer class detects the index at each such prime by local evaluation. For smooth degree $d$ hypersurfaces in $\mathbf P^N_K$, $N\ge4$, the possible prime-to-$p$ parts of the index are exactly the prime-to-$p$ divisors of $d/\gcd(d,\mathrm{lcm}(1,\ldots,N))$. We construct smooth examples of each predicted index with prescribed local indices and give a genus-two counterexample to dropping the first cohomology hypothesis.
\end{abstract}

\section{Introduction}

Let \(k=\FF\), let \(C/k\) be a smooth projective connected curve and put
\(K=k(C)\). For a nonempty proper \(K\)-scheme \(Y\) of dimension \(n\), set
\[
 I(Y)=\gcd_{y\ {\rm closed}}[\kappa(y):K],\qquad
 E_i(Y)=\gcd_{\dim\Supp\EE\le i}\chi(Y,\EE)
 \quad(0\le i\le n),
\]
where \(\EE\) is coherent and Euler characteristics are taken over the
ground field. We take positive generators. Thus \(I(Y)\) is the least
positive degree of an integral linear combination of closed points.
The \(E_i\) generate the Esnault--Levine--Wittenberg ideals
\(\elw_i(Y)\) of \cite{Kollar}. Composition series for sheaves with finite
support give
\begin{equation}\label{eq:chain}
 E_n(Y)\mid E_{n-1}(Y)\mid\cdots\mid E_0(Y)=I(Y).
\end{equation}
Our question is how much of the index these Euler characteristics detect.

\paragraph{Arithmetic input.}
We use the following external assertion for the fixed characteristic \(p\).
\begin{quote}
\(\tate\) For every smooth projective geometrically connected surface
\(S_0\) over a finite field \(k_0\subset k\) and every prime \(\ell\ne p\),
the image of \(\Pic(S_0)\otimes\Ql\) in
\(H^2_{\et}(S_0\times_{k_0}k,\Ql(1))\) is the space of Frobenius invariants.
\end{quote}
This is the divisor assertion of the surface theorem in \cite{OAI}.
We state the dependence explicitly throughout. In particular, the results
below can be read as implications from \(\tate\).

\begin{theorem}\label{th:main}
Assume \(\tate\). Let \(Y/K\) be smooth, projective and geometrically
connected of dimension \(n\), with \(H^1(Y,\OO_Y)=H^2(Y,\OO_Y)=0\).
For every \(0\le i\le n\),
\begin{equation}\label{eq:main}
 E_i(Y)\Z[1/p]=I(Y)\Z[1/p],
 \qquad
 \frac{I(Y)}{E_i(Y)}\ \Bigm|\ p^{\lfloor n/(p-1)\rfloor}.
\end{equation}
The same statements hold over every finite extension of \(K\).
If \(\chi(Y,\OO_Y)=1\), then \(I(Y)\) divides \(p^{\lfloor n/(p-1)\rfloor}\).
In particular, if also \(p>n+1\), there exists a zero-cycle of degree one.
\end{theorem}

The last assertion applies to every \(\OO\)-acyclic \(Y\), meaning that
all higher cohomology of \(\OO_Y\) vanishes. A zero-cycle of degree one
can have negative coefficients, so this gives no rational point assertion.
The equality fails in general if only \(H^2(Y,\OO_Y)=0\) is assumed,
even over \(\overline{\F}_3(t)\) (Proposition~\ref{prop:example}).

For \(b>0\) write \(b_{p'}=b/p^{v_p(b)}\), and set
\[
 L_N=\lcm(1,\ldots,N),\qquad D_{d,N}=d/\gcd(d,L_N).
\]
The next result determines a whole set of possible indices over each
fixed function field.

\begin{theorem}\label{th:hyp}
Assume \(\tate\). Fix \(N\ge4\) and \(d\ge1\).
As \(X\) varies over smooth hypersurfaces of degree \(d\) in \(\PP^N_K\),
\[
 \big\{I(X)_{p'}\big\}
   =\big\{e\ge1:e\mid D_{d,N},\ p\nmid e\big\}.
\]
If \(p>N\) or \(p\nmid d\), the possible values of \(I(X)\) are exactly
the positive divisors of \(D_{d,N}\). In every characteristic, each
divisor \(e\mid D_{d,N}\) occurs as the full index of a smooth example
with a closed point of degree \(e\) separable over \(K\). This realization statement holds
for \(N\ge2\) and is independent of \(\tate\).
\end{theorem}

For instance, in \(\PP^4\) a smooth degree \(12\) hypersurface has
index one if \(p\ge5\). For degree \(72\) in the same space and the same
range of characteristics the indices are \(1,2,3,6\). Both statements
hold for every choice of \(C\).

\subsection{Relation to existing results}

Esnault, Levine and Wittenberg \cite[Theorem~2 and \S4]{ELW} prove
index divisibilities over fraction fields of excellent Henselian discrete
valuation rings with algebraically closed residue field. Their calculation of
\(D_{d,N}\) and their diagonal example supply the starting point for
Section~\ref{sec:hyp}. The passage from each completion to \(K\) would
require a global argument. In particular, local indices divide the global
index, which gives the opposite direction to the desired upper bound.

Over \(k(C)\), Colliot-Th\'el\`ene and Szamuely
\cite[Theorems~6.1 and 6.2]{CTS} deduce zero-cycle results from Schoen's
theorem under additional geometric and local hypotheses or a Brauer--Manin
hypothesis over a finite field of definition. Ottem and Suzuki
\cite[Proposition~4.4]{OS} obtain a \(p\)-power index for a smooth generic
fibre of Euler characteristic one when a smooth projective total space
has \(b_2=\rho\), assuming \(\tate\). They also exhibit a contrasting
even-index example over a complex function field. The Euler characteristic
calculation for arbitrary coherent sheaves is due to Wittenberg
\cite[Appendix, Proposition~A.6]{OS}. We give its flat-family form below.
The recent work of Tian and Xu \cite{TX} concerns geometrically separably
rationally connected fibrations and integral cycle classes over finite
fields.

Our argument computes the index using the fibre class on \emph{any}
smooth projective alteration of degree prime to the chosen \(\ell\).
The alteration can acquire extra cohomology. We isolate the part needed
for the index by closing a finite flat correspondence and retain control
of the fibre class on the compact space. A single invertible class in
localized \(K\)-theory then transfers all Euler characteristics. This
avoids a smooth compactification assumption, a condition on the entire
second cohomology of the alteration, and any local solubility hypothesis.
Section~\ref{sec:spectrum} gives a criterion using just one good fibre.
Theorem~\ref{th:kummer} detects the degree obstruction by a Kummer
class at a single place. Theorem~\ref{th:real} prescribes local indices
at finitely many places while controlling the global index.

\section{An index formula on an alteration}\label{sec:formula}

Fix \(\ell\ne p\). We write \(H^j\) for geometric \'etale cohomology,
with the indicated coefficients, and \(M_{\free}\) for the quotient
of a finitely generated module by its torsion subgroup. Every variety
over \(k\) and every finite diagram used below descends to a finite
subfield. We use geometric Frobenius \(\fr\) for such a descent.
Enlarging the field replaces \(\fr\) by a positive power. Two descents
become isomorphic after a common finite extension, since the isomorphism
over \(k\) is defined over some finite subfield. Thus the condition that
all eigenvalues be roots of unity is independent of this choice.

Choose an integral projective model \(\XX\to C\) of \(Y\), for instance
by taking the reduced closure in a projective space over \(C\).
Choose a nonempty affine open \(U\subset C\) on which
\(f:\YY=\XX_U\to U\) is smooth and has geometrically connected fibres.
We use the condition
\begin{equation*}\tag{\(\mathrm{F}_\ell\)}\label{eq:F}
 \text{All eigenvalues of \(\fr\) on \(H^2(\YY,\Ql(1))\)
 are roots of unity.}
\end{equation*}
It suffices that this hold for one choice of \(U\) on the given model.

Let \(h:Z\to\XX\) be a proper dominant generically finite morphism
of degree \(a\) prime to \(\ell\), with \(Z/k\) smooth, integral and
projective. Such a morphism exists by Gabber's alteration theorem
\cite[Expos\'e~X, Theorem~2.1]{IT}. Indeed the base field is algebraically
closed, the alteration there is projective, and we can take a dominating
component of degree prime to \(\ell\). Put
\[
 g:Z\longrightarrow C,\quad W=Z_\eta,\quad
 \pi=h_\eta:W\longrightarrow Y,\quad m=\dim Z=n+1,
\]
where \(\eta\) is the generic point of \(C\). The morphism \(g\) is flat
since its local rings are torsion-free over the local rings of the smooth
curve. We impose no smoothness or geometric connectedness condition on
\(W/K\).

For a point \(c\in C(k)\) write \(F=g^*c\), using the same notation for
its divisor class and its first Chern class. Its class in the
N\'eron--Severi group is independent of \(c\), by algebraic equivalence.
Define
\[
 L=H^2(Z,\Zl(1))_{\free},\qquad
 J_\ell(Z/C)=\{\lambda(F):\lambda\in\Hom_{\Zl}(L,\Zl)\}.
\]
This is the ideal generated by the coordinates of \(F\) in any basis of
\(L\). It is nonzero since intersecting \(F\) with any ample class to
the power \(m-1\) gives a positive degree.

\begin{theorem}\label{th:formula}
Let \(Y/K\) be smooth, projective and geometrically connected.
Assume \(\tate\) and \eqref{eq:F}. For every \(h\) as above and every
\(0\le i\le n\) one has
\begin{equation}\label{eq:formula}
 I(Y)\Zl=I(W)\Zl=J_\ell(Z/C)=E_i(Y)\Zl.
\end{equation}
Equivalently, \(v_\ell(I(Y))\) is the largest \(r\) such that the fibre
class belongs to \(\ell^r\NS(Z)_{\free}\).
\end{theorem}

We prove the theorem in the next two sections. The first issue is to
realize the values on \(F\) of arbitrary integral linear functionals by
one-cycles. The second is to control the Euler characteristics on \(Y\)
by the same ideal.

\section{A correspondence preserving the fibre class}\label{sec:corr}

\begin{lemma}\label{lem:flat}
There is an open subset \(V\subset\YY\) whose complement in \(\YY\)
has codimension at least two such that
\(u:A=h^{-1}(V)\to V\) is finite flat of rank \(a\).
\end{lemma}

\begin{proof}
By properness the locus of positive-dimensional fibres is closed
in \(\YY\). If it contained a prime divisor, the inverse image of that
divisor would have a component of dimension at least \(m\), impossible
in the integral \(m\)-fold \(Z\) since \(h\) is dominant. Away from this
locus the map is proper and quasi-finite, hence finite. Its direct image
of the structure sheaf is torsion-free, by integrality and dominance.
At each codimension-one point of the smooth target it is therefore
free over a discrete valuation ring. Removing the remaining nonfree
locus gives the stated \(V\).
\end{proof}

Write \(p_1,p_2\) for the two projections of \(Z\times_k Z\).
Form the fundamental cycle of \(A\times_V A\), with lengths at the
generic points, and take the closure of each component with that
multiplicity. Denote the resulting cycle by \(\Gamma\). The first
projection on the finite flat product has rank \(a\), so the cycle is
of dimension \(m\) and
\begin{equation}\label{eq:support}
 |\Gamma|\subset Z\times_C Z,\qquad p_{1*}\Gamma=a[Z].
\end{equation}
Indeed, the fibre product over \(C\) is closed and the pushforward
identity can be checked at the generic point. Lengths matter here
when \(h\) is inseparable. Define an integral endomorphism of
\(H^2(Z,\Zl(1))\), and hence of \(L\), by
\[
 T(x)=p_{1*}\big(\cl(\Gamma)\smile p_2^*x\big).
\]

\begin{lemma}\label{lem:action}
One has \(T(F)=aF\). On rational cohomology the restriction of \(T\)
to the open set in its first variable factors as
\[
 H^2(Z,\Ql(1))\longrightarrow H^2(V,\Ql(1))
      \xrightarrow{u^*} H^2(A,\Ql(1)).
\]
All maps are Frobenius equivariant after a common finite extension of
the field of definition.
\end{lemma}

\begin{proof}
On every component of \(\Gamma\) the pullbacks of \(\OO_Z(F)\) by
the two projections agree, as both come from \(C\). Intersecting with
the first Chern classes, pushing forward and applying
\eqref{eq:support} gives
\[
 p_{1*}(\Gamma\cdot p_2^*F)
   =p_{1*}(\Gamma\cdot p_1^*F)=aF
\]
in the Chow group, hence also in cohomology. This computation must be
made on \(Z\), since the cohomological fibre class restricts to zero
over the affine base \(U\).

Let \(G\subset V\times Z\) be the graph in the order
\(z\mapsto(u(z),z)\) for \(z\in A\). It is closed, being the restriction
of the transposed graph of \(h\) in \(\XX\times Z\). Its inverse image
under the flat map \(u\times 1_Z:A\times Z\to V\times Z\) is
\(A\times_V A\), closed in \(A\times Z\). Thus
\[
 \Gamma|_{A\times Z}=(u\times 1_Z)^*[G]
\]
as cycles. In particular, passage to the closure added no components
over \(A\). Compatibility of cycle classes with flat pullback
\cite[Cycle, Th\'eor\`eme~2.3.8]{SGA} gives the corresponding equality
in cohomology. With \(q_1,q_2\) the projections from \(V\times Z\), the
first arrow in the assertion is
\[
 x\longmapsto q_{1*}\big(\cl(G)\smile q_2^*x\big).
\]
Indeed, integration along the smooth proper factor \(Z\) commutes with
base change, first by the open immersion and then by \(u\). Finally,
the varieties, maps and cycle components involved descend together to
a finite field, which proves equivariance.
\end{proof}

\begin{lemma}\label{lem:semi}
Assume \(\tate\). For a smooth projective connected \(k\)-variety \(P\),
some positive power of \(\fr\) is the identity on the sum of the generalized
eigenspaces with root-of-unity eigenvalues in
\(H^2(P,\Ql(1))\otimes_{\Ql}\overline{\Q}_\ell\).
\end{lemma}

\begin{proof}
The assertion for curves follows from the trace map, and for points
the space vanishes. In dimension at least three take successive smooth
geometrically connected hyperplane sections down to a surface, using
Bertini over \(k\), and enlarge the finite field to define them.
Weak Lefschetz injects the cohomology in question into that of the
surface. Passing to a power preserves the distinction between roots
of unity and other eigenvalues.

On a surface \(S\) the image of \(\NS(S)\otimes\Ql\) is nondegenerate
for cup product by the Hodge index theorem. Some Frobenius power fixes
this subspace pointwise, since it has finitely many divisor generators.
Its orthogonal complement is stable. A root-of-unity eigenvalue on the
complement would give a nonzero invariant there after a further extension,
contrary to \(\tate\) over that extension. Here taking invariants
commutes with extension of the coefficient field. The orthogonal direct
sum also rules out a nontrivial Jordan block at such an eigenvalue.
\end{proof}

\begin{proposition}\label{prop:cycle}
Under \(\tate\) and \eqref{eq:F}, \(J_\ell(Z/C)=I(W)\Zl\).
\end{proposition}

\begin{proof}
For a smooth \(k\)-variety, deleting a closed subset of codimension at
least two preserves \(H^2(-,\Ql(1))\). For an arbitrary dense open
the kernel of restriction in that degree is generated by the classes
of the divisorial components of the complement. Indeed, stratifying by
smooth locally closed pieces and applying purity shows that cohomology
with supports in codimension at least two vanishes in degrees below
four. One may therefore discard singular loci, pairwise intersections
and the higher-codimension components of the reduced boundary. For the
remaining disjoint smooth divisors the assertion follows by localization
and the codimension-one Gysin map.

It follows that \(H^2(V,\Ql(1))=H^2(\YY,\Ql(1))\), and the kernel of
restriction from \(Z\) to \(A\) is spanned by divisor classes defined
over finite extensions. Lemma~\ref{lem:action} and \eqref{eq:F} now show
that all eigenvalues on the rational image of \(T\) are roots of unity.
Indeed this holds both on its intersection with the kernel and on the
image after restriction. By Lemma~\ref{lem:semi} a power of \(\fr\)
fixes the rational image pointwise, hence also \(T(L)\) since \(L\) is
torsion-free.

For \(\lambda\in L^\vee\), the functional \(\lambda T\) is fixed by
the same power, by equivariance of \(T\). Integral Poincar\'e duality
modulo torsion \cite[Theorem~1.2]{Zarhin} identifies \(L^\vee\) with
\[
 H^{2m-2}(Z,\Zl(m-1))_{\free}
\]
by cup product and trace. Choose an integral lift \(\beta\) of the
element corresponding to \(\lambda T\). Its orbit is finite, since
its image has finite orbit and the torsion subgroup is finite. Thus
\(\beta\) is fixed by an open subgroup of the Galois group of a finite
field of definition.

We use Schoen's theorem \cite[Theorem~0.5]{Schoen} in the form
\cite[Theorem~1.1]{CTS}. Under \(\tate\), every such integral class
over \(k\) is the image of an element of \(\CH_1(Z)\otimes\Zl\).
For \(m=1\) this also follows directly from the fundamental class.
The assertion used here allows a finite extension of constants.
Pairing the resulting cycle with \(F\) gives
\[
 \deg(\beta\smile F)=\lambda(T(F))=a\lambda(F).
\]
Vertical curves have intersection zero with \(F\), and a horizontal
integral curve has intersection equal to the degree of its function field
over \(K\), including any inseparable factor. These degrees generate
\(I(W)\Z\), since every closed point of \(W\) has such a closure.
Consequently \(a\lambda(F)\in I(W)\Zl\), and \(a\) is a unit in
\(\Zl\). Conversely every integral curve gives a functional on \(L\)
by cup product and trace, so all these intersection degrees belong to
\(J_\ell(Z/C)\).
\end{proof}

\section{Euler characteristics and transfer}\label{sec:transfer}

\begin{lemma}\label{lem:rr}
Write \(J_\ell(Z/C)=\ell^r\Zl\). Then \(r\) is the largest integer
such that \(F\in\ell^r\NS(Z)_{\free}\). For every coherent sheaf
\(\EE\) on \(W\), \(\ell^r\mid\chi(W,\EE)\).
\end{lemma}

\begin{proof}
The Kummer sequences give
\[
 0\longrightarrow\NS(Z)\otimes\Zl
 \longrightarrow H^2(Z,\Zl(1))
 \longrightarrow T_\ell\Br(Z)\longrightarrow0 .
\]
Indeed \(\Pic^0(Z)(k)\) is divisible, \(\NS(Z)\) is finitely generated,
and the left terms modulo \(\ell^j\) have surjective transition maps.
The Tate module on the right is torsion-free, so the left lattice
remains saturated after passing to free quotients. In an integral basis
of \(\NS(Z)_{\free}\), divisibility of the coordinates by \(\ell^r\)
can be tested over \(\Zl\). This proves the first assertion.

Set \(b=\ell^r\). Choose a Cartier divisor \(H\) on \(Z\) with
\(F-bH\) torsion in \(\NS(Z)\), so \(F\) and \(bH\) are numerically
equivalent. Since \(F\) is pulled back from a curve, \(F^2=0\) in the
Chow ring. Consequently \(H^j\) for \(j\ge2\) contributes zero to any
top intersection.

We follow Wittenberg \cite[Appendix, Proposition~A.6]{OS}, keeping the
Riemann--Roch calculation on the smooth total space. For a vector bundle
\(B\) on \(Z\) and a divisor \(D\) the difference
\(\chi(Z,B(D))-\chi(Z,B)\) is the degree of the top component of
\(\ch(B)(\exp(D)-1)\td(T_Z)\). It follows that
\[
 \chi(Z,B(F))-\chi(Z,B)
       =b\big(\chi(Z,B(H))-\chi(Z,B)\big).
\]
On the other hand \(\OO_Z(F)|_F\) is trivial, being pulled back from
the point \(c\). The Cartier divisor sequence and flat constancy of
Euler characteristics for \(g\) identify the left side with
\(\chi(F,B|_F)=\chi(W,B|_W)\), also for a nonreduced special fibre.
Every coherent sheaf on \(W\) spreads out over a nonempty open of
\(C\) and extends to a coherent sheaf on \(Z\) by coherent extension
on a noetherian scheme. A finite locally free resolution exists on
the smooth projective \(Z\). Restriction to the generic fibre is exact.
Taking alternating sums proves the assertion.
\end{proof}

\begin{lemma}\label{lem:transfer}
Let \(\pi:W\to Y\) be a proper dominant generically finite morphism
of integral projective varieties over a field, of degree \(a\) prime
to \(\ell\), with \(Y\) smooth. If \(\ell^r\) divides all coherent Euler
characteristics on \(W\), it divides all coherent Euler characteristics
on \(Y\).
\end{lemma}

\begin{proof}
Write \(K_0\) for the Grothendieck ring of vector bundles and \(G_0\)
for the Grothendieck group of coherent sheaves. We use
\(K_0(Y)=G_0(Y)\) by finite locally free resolutions. The class
\[
 w=\sum_j(-1)^j[R^j\pi_*\OO_W]\in K_0(Y)
\]
has rank \(a\), by restriction to the generic point. Put
\(v=w-a[\OO_Y]\). Multiplication by \(v\) lowers by one the filtration
on \(G_0(Y)\) by dimension of support. Indeed the term of dimension
at most \(s\) is generated by the classes of \(\OO_D\) for integral
closed \(D\subset Y\) of dimension at most \(s\), by d\'evissage
\cite[Tags 01YC and 0FEV]{Stacks}. On a dense open of \(D\) the
bundles representing \(v\) become trivial, and their virtual rank is
zero. Localization on \(D\), followed by pushforward to \(Y\), places
\(v[\OO_D]\) in the next lower term. Applying this to \([\OO_Y]\)
repeatedly gives \(v^{\dim Y+1}=0\).

Hence \(w\) is a unit in \(K_0(Y)\otimes\Z_{(\ell)}\), with inverse
\(a^{-1}\sum_{j=0}^{\dim Y}(-v/a)^j\). Given a coherent sheaf
\(\EE\) on \(Y\), put \(x=w^{-1}[\EE]\) there. The projection formula
for vector bundles and additivity give
\[
 \chi(Y,\EE)=\chi(Y,wx)=\chi(W,\pi^*x)
      \in\ell^r\Z_{(\ell)} .
\]
Only virtual vector bundles are pulled back, so \(\pi\) need not be
flat. Intersecting with \(\Z\) gives the claimed divisibility.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:formula}]
By Proposition~\ref{prop:cycle} and Lemmas~\ref{lem:rr}
and~\ref{lem:transfer} we have
\[
 E_n(Y)\Zl\subseteq J_\ell(Z/C)=I(W)\Zl
       \subseteq I(Y)\Zl\subseteq E_n(Y)\Zl .
\]
The penultimate inclusion follows by pushing forward closed points, and
the last from \eqref{eq:chain}. This proves all equalities including
the intermediate ideals. The statement concerning \(\NS\) is the
first part of Lemma~\ref{lem:rr}.
\end{proof}

\section{A test on one fibre and the characteristic prime}\label{sec:spectrum}

\begin{proposition}\label{prop:test}
For a smooth projective family \(f:\YY\to U\) as in
Section~\ref{sec:formula}, let \(P\) be one fibre at a \(k\)-point.
If \(H^1(P,\Ql)=0\), the restriction map
\[
 H^2(\YY,\Ql(1))\ \longrightarrow\ H^2(P,\Ql(1))
\]
is injective. In particular \eqref{eq:F} holds if in addition all
Frobenius eigenvalues on the target are roots of unity. The latter
condition holds if either \(b_2(P)=\rk\NS(P)\) or
\(H^2(P,\OO_P)=0\).
\end{proposition}

\begin{proof}
By smooth proper base change the sheaves \(R^jf_*\Ql(1)\) are lisse,
and \(R^1f_*\Ql(1)=0\) by the hypothesis at one point. The base is a
smooth affine curve over an algebraically closed field, so its
\(\ell\)-cohomological dimension is at most one. The Leray spectral
sequence identifies the source with
\(H^0(U,R^2 f_*\Ql(1))\). Evaluation of a section of a lisse sheaf
on a connected base is injective at every geometric point. The map is
Frobenius equivariant on choosing a finite field over which the family
and the point are defined. If \(b_2(P)=\rk\NS(P)\), Kummer shows
that the target is spanned by divisor classes, giving the assertion.

Suppose \(H^2(P,\OO_P)=0\). Descend \(P\) to \(P_0/\F_q\) for some
\(q\), so \(H^2(P_0,\OO_{P_0})=0\) by base change. The truncation
sequences of sheaves of abelian groups
\[
 0\longrightarrow\OO_{P_0}\xrightarrow{V^{j-1}}W_j\OO_{P_0}
       \longrightarrow W_{j-1}\OO_{P_0}\longrightarrow0
       \qquad(j\ge2)
\]
give \(H^2(P_0,W_j\OO_{P_0})=0\) inductively, where \(W_j\) denotes
the length \(j\) Witt vectors and \(V\) Verschiebung. Also
\(H^1(P_0,W_j\OO_{P_0})\) is finite by the same sequences and
properness over a finite field. Thus the derived inverse limit in
degree one vanishes. Taking the limit gives
\(H^2(P_0,W\OO_{P_0})=0\) (on affine opens the truncated sheaves
are acyclic with surjective truncations). By the slope comparison of
\cite[Theorem~1.1]{BBE}, using the smooth proper comparison with
crystalline cohomology, the part of rational crystalline \(H^2\)
of slopes below one vanishes.

Let \(\alpha\) be an eigenvalue on untwisted \'etale \(H^2\).
The Weil conjectures \cite{Deligne} give algebraic integrality and
absolute value \(q\) at every complex embedding, with characteristic
polynomial over \(\Z\). The comparison of Frobenius polynomials
\cite[Theorem~1]{KM} gives
\(v(\alpha)\ge v(q)\) at every place above \(p\), since all conjugates
occur and slopes are normalized with respect to \(q\).
Thus \(\alpha/q\) is an algebraic integer with all complex conjugates of
absolute value one. Kronecker's theorem makes it a root of unity, as
required for the twist.
\end{proof}

\begin{remark}
For the injectivity argument it suffices to control Frobenius on
the invariant subspace \(H^0(U,R^2 f_*\Ql(1))\). The individual fibre
can have other eigenvalues. Conversely, the one-fibre criterion can
be used without vanishing of the coherent \(H^2\) of the generic
fibre. For example, under \(\tate\) a family of K3 surfaces having
one good fibre of Picard rank \(22\) has generic index with prime-to-\(p\)
part dividing \(2\), by \(\chi(\OO)=2\).
\end{remark}

\begin{lemma}\label{lem:todd}
For every smooth projective \(n\)-fold \(Y\) over a field,
\[
 I(Y)\mid \tau_n E_n(Y),\qquad
 \tau_n=\prod_{s\ {\rm prime}}s^{\lfloor n/(s-1)\rfloor}.
\]
\end{lemma}

\begin{proof}
We spell out the denominator argument for the smooth case in arbitrary
characteristic, using the Todd numbers of \cite[(28.1)]{Kollar}.
For each prime \(s\), Legendre's formula gives
\(v_s((j+1)!)\le\lfloor j/(s-1)\rfloor\).
Consequently the coefficient of degree \(j\) in
\((1-\exp(-x))/x\) has denominator dividing \(\tau_j\).
The same holds for the reciprocal series, by the recursion for the
inverse and the divisibility \(\tau_i\tau_j\mid\tau_{i+j}\).
It also holds for \(\exp(x)\). In formal Chern roots the degree
\(n\) part of \(\ch(B)\td(T_Y)\), multiplied by \(\tau_n\), is
therefore a polynomial with integral coefficients symmetric in the
roots of each bundle separately. Expressing it in elementary symmetric
functions produces an integral zero-cycle class. Its degree equals
\(\tau_n\chi(Y,B)\) by Riemann--Roch \cite[\S15]{Fulton}, and thus is
a multiple of \(I(Y)\). Finite locally free resolutions give the
assertion for all coherent sheaves.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By semicontinuity, after shrinking \(U\) every fibre \(P\) has
\(H^1(P,\OO_P)=H^2(P,\OO_P)=0\). The tangent space of the Picard
scheme at the identity is \(H^1(P,\OO_P)\), so its reduced identity
component is trivial. Kummer then gives \(H^1(P,\Ql)=0\), since the
remaining N\'eron--Severi group is finitely generated. Apply
Proposition~\ref{prop:test} and Theorem~\ref{th:formula} for every
\(\ell\ne p\). Thus \(I(Y)/E_n(Y)\) is a power of \(p\).
Lemma~\ref{lem:todd} bounds its exponent, and \eqref{eq:chain} gives
\eqref{eq:main} for each \(i\). If \(\chi(Y,\OO_Y)=1\), then \(E_n(Y)=1\).
Finally, any finite extension of \(K\) is the function field of the
normalization of \(C\) in that extension, a smooth projective connected
curve over the perfect field \(k\). Coherent cohomology commutes with
field extension, so the argument applies there as well.
\end{proof}

\section{A local formula for the index}\label{sec:local}

For a closed point \(v\in C\), let \(K_v\) be the completion of \(K\)
and write \(I_v=I(Y_{K_v})\). Put \(D(Y)=\lcm_v I_v\). This is finite
and divides \(I(Y)\), since base change preserves degrees of zero-cycles.
In fact \(I_v=1\) on the smooth open by Hensel's lemma. The following
bound uses the Picard group of \(Y\) over \(K\) itself.

The proof gives a single Kummer class which detects the full
\(\ell\)-part of the global index. We describe the pairing on cycles
explicitly, in the spirit of Colliot-Th\'el\`ene and Gille \cite[\S5]{CTG} and of Wittenberg's
appendix \cite[Theorem~A.1 and Proposition~A.4]{OS} over a complex
function field.

For \(M\) a power of \(\ell\), take \(\alpha\in H^1_{\et}(Y,\mu_M)\).
For a closed point \(y\) of \(Y_{K_v}\) with residue field \(L\),
let \(\langle y,\alpha\rangle_v\in\Q/\Z\) be
\(\operatorname{ord}_L(\alpha(y))/M\) modulo \(\Z\), using
\(H^1(L,\mu_M)=L^*/L^{*M}\) and the normalized valuation. Extend
linearly to zero-cycles. This is the valuation of the norm divided by
\(M\), since the residue fields are all \(k\). For a family \((z_v)\)
the sum of the local values is finite. Indeed, the torsor extends over
a proper model on some dense open of \(C\), and points extend to the
valuation rings there by properness. Evaluation on a valuation ring
gives a unit modulo \(M\)-th powers by Kummer. A global zero-cycle
has sum zero. For a closed point of residue field \(E\), the local
norms with base change multiplicities give the specializations of
the norm from \(E\) to \(K\), by taking determinants on
\(E\otimes_K K_v\). The claim follows from the product formula on \(C\).

\begin{theorem}\label{th:kummer}
Under the assumptions of Theorem~\ref{th:formula}, set
\(b=\ell^{v_\ell(I(Y))}\) and fix any \(c\in C(k)\).
There exist an \(\ell\)-power \(M\) and
\(\alpha\in H^1_{\et}(Y,\mu_M)\) such that for every \(v\) and
every local zero-cycle \(z_v\),
\begin{equation}\label{eq:detect}
 \langle z_v,\alpha\rangle_v
    =\mathbf 1_{v=c}\,\frac{\deg z_v}{b}\quad\text{in }\Q/\Z .
\end{equation}
Thus for any family of common degree \(d_0\), the sum for this one class
vanishes exactly when \(d_0\in I(Y)\Z_{(\ell)}\).
\end{theorem}

\begin{proof}
If \(b=1\), use the zero class. Otherwise, by Theorem~\ref{th:formula} there is
a Cartier divisor \(H\) on \(Z\) such that \(bH-F\) has torsion class
in \(\NS(Z)\), with \(F=g^*c\). Every point of
\(\Pic^0(Z)(k)\) is torsion, since it is defined over a finite field
in a group of finite type. Hence there exist \(j>0\) and
\(\varphi\in k(Z)^*\) such that
\begin{equation}\label{eq:div}
 \operatorname{div}_Z(\varphi)=bjH-jF .
\end{equation}
The integer \(j\) can have an \(\ell\)-part.

The generic fibre \(W\) is regular, since its local rings are
localizations of regular rings. Set \(\psi=N_{k(Z)/K(Y)}(\varphi)\).
Restricting \eqref{eq:div} to \(W\) and pushing down principal divisors
\cite[Tag 02RT]{Stacks} gives
\[
 \operatorname{div}_Y(\psi)=bj\,\pi_*(H|_W).
\]
Write \(j=\ell^t j_0\) with \(\ell\nmid j_0\), and set \(M=b\ell^t\).
The divisor of \(\psi\) is \(M\) times a Cartier divisor \(D\) on
the smooth \(Y\). Consequently \(\psi\) defines a Kummer class
\(\alpha_0\in H^1_{\et}(Y,\mu_M)\). Explicitly, for local equations
\(d_i\) of \(D\), take the torsors of \(M\)-th roots of the units
\(\psi/d_i^M\), glued by the ratios of the \(d_i\).

Choose a dense open of \(Y\) where \(\pi\) is finite flat of rank \(a\),
\(\psi\) is a unit and the inverse image avoids \(\Supp(H|_W)\).
This is possible by properness and generic finiteness. For any finite
extension \(L/K_v\), take an \(L\)-point \(y\) of this open. The fibre algebra of \(\pi\) at \(y\) is a
product of local Artin algebras of lengths \(n_i\) and residue fields
\(M_i/L\). The determinant defining the norm commutes with specialization
on the finite flat open. A composition series of each factor therefore
gives, writing \(\varphi_i\) for the residue values,
\[
 \psi(y)=\prod_i N_{M_i/L}(\varphi_i)^{n_i},
 \qquad \sum_i n_i[M_i:L]=a .
\]
Here \(\varphi\) is a unit above the open by \eqref{eq:div}.

Use valuations with value group \(\Z\) on all the complete fields.
Every finite extension of \(K_v\) has residue field \(k\) and ramification
index equal to its degree. Indeed the integral closure is a finite
free module over the complete discrete valuation ring, and reduction
modulo a uniformizer computes the rank. In particular
\(\operatorname{ord}_L N_{M_i/L}(x)=\operatorname{ord}_{M_i}(x)\),
also for inseparable extensions, by the determinant length formula.
Each \(M_i\)-point extends to the valuation ring by properness of
\(Z\to C\). Pulling back the Cartier equality \eqref{eq:div} along this
extension gives
\[
 \operatorname{ord}_{M_i}(\varphi_i)
   \equiv -j[M_i:K_v]\,\mathbf 1_{v=c}\pmod{bj}.
\]
The generic point avoids the supports, so this pullback is defined.
Hence
\[
 \operatorname{ord}_L(\psi(y))
     \equiv -ja[L:K_v]\,\mathbf 1_{v=c}\pmod{bj}.
\]
Dividing by \(M\) gives the value
\(-j_0a[L:K_v]\mathbf 1_{v=c}/b\) modulo \(\Z\).

This equality for evaluation of \(\alpha_0\) extends to every
\(L\)-point. In fact the valuation modulo \(M\) of a local unit
representative is locally constant in the valuation topology.
The indicated open has dense \(L\)-points in \(Y(L)\). To see this,
use \'etale coordinates near any \(L\)-point. The inverse function
theorem over \(L\) gives a neighbourhood mapped homeomorphically onto
an open ball. The image of the excluded subvariety lies in a proper
closed subset of the coordinate space by dimension, and a nonzero
polynomial cannot vanish on a ball. This also covers dimension zero
with empty excluded locus. Taking \(L\) to be the residue field of
each closed point and multiplying \(\alpha_0\) by an inverse of
\(-j_0a\) modulo \(b\) proves \eqref{eq:detect}. The modulus \(M\)
can exceed \(b\). No cancellation of a nonunit in a residue ring is
needed.
\end{proof}

\begin{corollary}\label{th:local}
Keep the assumptions of Theorem~\ref{th:formula}. If the
\(\ell\)-primary torsion in \(\Pic(Y)\) is killed by \(\ell^s\), then
\[
 0\le v_\ell(I(Y))-\max_v v_\ell(I_v)\le s.
\]
In particular equality of the global valuation and the maximum local
valuation holds whenever \(\Pic(Y)[\ell]=0\).
\end{corollary}

\begin{proof}
Kummer gives an exact sequence
\[
 K^*/K^{*M}\longrightarrow H^1_{\et}(Y,\mu_M)
             \longrightarrow\Pic(Y)[M]\longrightarrow0
\]
since \(H^0(Y,\OO_Y)=K\). Thus \(\ell^s\alpha\) comes from \(K^*\).
For any collection of local zero-cycles of degree \(D(Y)\), which exist
by definition, the sum for this class vanishes by the product formula.
By \eqref{eq:detect}, \(b\mid \ell^s D(Y)\), giving the upper bound.
The lower bound follows from \(D(Y)\mid I(Y)\).
\end{proof}

\begin{corollary}\label{cor:local}
Assume \(\tate\). A smooth complete intersection \(X\) of dimension
at least three in projective space over \(K\) satisfies
\[
 I(X)_{p'}=\lcm_v I(X_{K_v})_{p'} .
\]
\end{corollary}

\begin{proof}
The Koszul resolution and the cohomology of line bundles on projective
space give \(H^i(X,\OO_X)=0\) for \(0<i<\dim X\) and
\(H^0(X,\OO_X)=K\), also after base change. Indeed, in the resolution
the negative twists have cohomology only in the ambient top degree,
and the length is the codimension. By the Grothendieck--Lefschetz
theorem \cite[Expos\'e~XII, Corollaire~3.7]{SGA2},
\(\Pic(X_{\overline K})=\Z[\OO(1)]\). The map from \(\Pic(X)\) is
injective, since a geometrically trivial line bundle has a nowhere
vanishing section by base change of \(H^0\). Apply
Proposition~\ref{prop:test} as in Theorem~\ref{th:main}, and then
Corollary~\ref{th:local} for each \(\ell\ne p\).
\end{proof}

\section{Hypersurfaces with prescribed indices}\label{sec:hyp}

\subsection{The upper bound}
Let \(X\subset\PP^N_K\) be smooth of degree \(d\) with \(N\ge4\).
For each \(1\le j\le N\) cut by a \(j\)-plane not contained in \(X\),
obtaining \(X_j\). The restriction sequence on the plane gives
\[
 \chi(X,\OO_{X_j})=1-(-1)^j\binom{d-1}{j}.
\]
The gcd of these \(N\) integers is \(D_{d,N}\) by
\cite[Lemma~4.3]{ELW}. Indeed their expression for the gcd is
\(\gcd_{\delta\mid d,\ \delta\le N}d/\delta\), which has the same
valuation at every prime as \(D_{d,N}\). Hence \(E_{N-1}(X)\mid D_{d,N}\).
Under \(\tate\), Theorem~\ref{th:main} gives
\(I(X)_{p'}\mid (D_{d,N})_{p'}\), and gives \(I(X)\mid D_{d,N}\)
when \(p>N\). The latter divisibility also holds when \(p\nmid d\)
since the line section has degree \(d\).

\subsection{Prescribing the local indices}
The construction below refines the weighted diagonal example of
\cite[Proposition~4.4]{ELW}. That example already realizes the largest
value \(D_{d,N}\) over a discretely valued field with uniformizer in the
field. We allow the requested value to vary with the place, retain a
separable point of minimal degree and impose geometric smoothness even
when \(p\mid d\).

\begin{theorem}\label{th:real}
Let \(N\ge2\), \(d\ge1\), and let \(S\) be a nonempty finite set of
points of \(C(k)\). For each \(v\in S\) fix a positive divisor \(e_v\)
of \(D_{d,N}\) and set \(e=\lcm_{v\in S}e_v\). There is a smooth
hypersurface \(X\subset\PP^N_K\) of degree \(d\) with
\[
 I(X)=e,\qquad I(X_{K_v})=e_v\quad(v\in S).
\]
The global index and each prescribed local index are attained by
separable closed points. If \(N\ge3\), \(X\) can also be chosen to have
a \(K_v\)-point at every \(v\notin S\).
\end{theorem}

\begin{proof}
A hyperplane suffices if \(d=1\), so assume \(d\ge2\). Fix homogeneous
coordinates \(x_0,\ldots,x_N\), and the line
\(\Lambda=\{x_2=\cdots=x_N=0\}\). We first construct local conditions
on the coefficients, then realize them over \(K\).

\smallskip\noindent\emph{Step 1. A lower bound stable under perturbation.}
Fix \(v\in S\), choose a uniformizer \(t\) there and write \(f=e_v\)
and \(r=d/f\). Choose nonnegative weights \(w_0=0,w_1=r,w_2,\ldots,w_N\)
so that for each prime \(s\mid f\) they are pairwise distinct modulo
\(s^{v_s(r)+1}\). This is possible because \(f\mid D_{d,N}\) implies
\(v_s(r)\ge v_s(L_N)\) for \(s\mid f\), whence \(s^{v_s(r)+1}>N\).
The first two residues are distinct, the others can be filled in, and
the Chinese remainder theorem combines the choices. For \(f=1\) the
conditions are empty. Take \(M>\max_i w_i\). Require the equation at
\(v\) to have integral coefficients and be congruent coefficientwise to
\begin{equation}\label{eq:diag}
 \sum_{i=0}^N t^{w_i} x_i^d\pmod{t^M}.
\end{equation}

For a point over a finite extension \(L/K_v\) normalize coordinates to
have minimum valuation zero and put \(h=[L:K_v]\). The error has
valuation at least \(Mh\), strictly above the minimum valuation among
the displayed terms. Two of those terms must therefore attain that
minimum, so \(d\mid(w_i-w_j)h\) for distinct \(i,j\). For every
\(s\mid f\) the difference has valuation at most \(v_s(r)\). Thus
\(f\mid h\). This proves the desired local lower bound for every
equation in the indicated neighbourhood.

\smallskip\noindent\emph{Step 2. A factor of degree \(e\) on the line.}
Write \(z=x_0/x_1\) on \(\Lambda\). Locally factor
\(z^d+t^r=\prod_{j=1}^r(z^f-\xi_j t)\), where the \(\xi_j\in k^*\)
are the roots of \(T^r+1\) counted with multiplicities. Replace these
factors by
\[
 z^f+t^M z-\xi_j t+\lambda_j t^{M+1}
\]
with pairwise distinct \(\lambda_j\in k\). If \(f=1\), divide each
factor by its leading coefficient \(1+t^M\). These monic factors are
separable and irreducible. For \(f\ge2\) this follows from Eisenstein's
criterion and the nonzero derivative, and for \(f=1\) it is immediate.
They are pairwise coprime since their constant terms are distinct.
Their product retains the required congruence.

Let \(P_v\) be the product of the first \(e/f\) factors and \(Q_v\)
the product of the others, with empty product one. They have degrees
\(e,d-e\). Every monic polynomial sufficiently close to \(P_v\)
still splits as a product of separable irreducible factors of degree
\(f\). Indeed, the multiplication map on tuples of monic factors of
fixed degrees has invertible differential over \(K_v\) at a pairwise
coprime tuple, by reduction modulo each factor and the Chinese remainder
theorem. The Henselian inverse function theorem gives nearby factors,
which stay Eisenstein when \(f\ge2\), and separability is open. This
uses closeness in the field topology even when the reductions of the
factors have a common root.

Fix an auxiliary point \(u\notin S\). By Riemann--Roch on \(C\), choose
monic \(P,Q\in K[z]\) of the indicated degrees, with coefficients
regular away from \(u\), arbitrarily close to \(P_v,Q_v\) at all
\(v\in S\). Indeed, for any fixed finite jets the evaluation map from
\(H^0(C,\OO_C(Bu))\) onto them is surjective for \(B\) large, by
vanishing of \(H^1\) after subtracting the jet divisor. Fix the binary
part of the equation to be the degree \(d\) homogenization of \(PQ\).
Take the approximations close enough that \eqref{eq:diag} holds on
\(\Lambda\) and the asserted local factorization persists.

For any completion of this equation satisfying \eqref{eq:diag}, the
local factors of \(P\) give separable closed points of degree \(e_v\)
at each \(v\in S\). Every global closed point has degree divisible by
every \(e_v\), by base change of zero-cycles. Since \(P\) cuts out a
degree \(e\) subscheme of the line on \(X\), it must be irreducible
over \(K\), and it is separable by its factorization at any one of
these places. This proves the index assertions once the equation has
been completed.

\smallskip\noindent\emph{Step 3. Smoothness and the remaining places.}
Vary the coefficients of all monomials involving some \(x_j\) for
\(j\ge2\). Take them in \(H^0(C,\OO_C(Bu))\), with the jets of
\eqref{eq:diag} at \(S\), now choosing \(B\) greater than all pole
orders of the fixed binary coefficients. Prescribe their coefficients
of order \(-B\) at \(u\) so that multiplication by a local uniformizer
to the power \(B\) gives reduction \(x_0^{d-1}x_2\). This has a smooth
point \([1:0:\cdots:0]\), giving a \(K_u\)-point by Hensel's lemma.
For \(B\) large these affine conditions are consistent by Riemann--Roch.
Moreover, each coefficient can independently have arbitrary value at
any one further \(v\notin S\cup\{u\}\), uniformly in \(v\). Indeed,
subtracting one more point from the divisor of allowed variations
still leaves degree greater than \(2g(C)-2\).

Over \(\overline K\) with unrestricted coefficients off the line,
the general equation with our binary part is smooth. On \(x_j\ne0\),
\(j\ge2\), the free monomials \(x_j^d,x_i x_j^{d-1}\) for \(i\ne j\)
span values and first derivatives in affine coordinates. A singularity
at a fixed point thus imposes \(N+1\) independent conditions, whereas
the point varies in dimension \(N\). On the line only finitely many
geometric points lie on the hypersurface and all have \(x_1\ne0\).
At each, the coefficient of \(x_2x_1^{d-1}\) permits a nonzero normal
derivative, even for a repeated root of the binary form. This proves
the smoothness assertion by dimension and openness. The affine
parameter space of our sections over \(k\) maps, after scalar extension
to \(\overline K\) and evaluation at the generic point, onto the space
of free coefficients, since each direction has a nonzero allowed
variation. Hence the smoothness open pulls back to a nonempty open.

If \(N\ge3\), restrict at any remaining \(v\) to the two coordinate
lines in the variable pairs \((x_0,x_2)\) and \((x_0,x_3)\).
After setting the second variable in each pair to one, the reductions
are monic degree \(d\) polynomials with independent arbitrary lower
coefficients. For each, the vanishing of its discriminant is a proper
closed condition even in characteristic dividing \(d\), since \(k\)
has \(d\) distinct elements. Simultaneous vanishing has codimension two
in the parameter space at fixed \(v\). The incidence over the remaining
open of the curve therefore has dimension at most the parameter
dimension minus one. Outside the closure of its projection, at each
such place at least one polynomial has a simple root over \(k\),
giving a point over \(K_v\) by Hensel's lemma.

Finally the \(k\)-points of an affine space over the infinite field
\(k\) are Zariski dense even after extending scalars to \(\overline K\)
(by induction on the number of variables). We can therefore meet the
smoothness open and, when applicable, the open just obtained
simultaneously. This completes the construction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hyp}]
Combine the upper bound with Theorem~\ref{th:real} for a singleton \(S\).
Taking \(e\) prime to \(p\) realizes each requested prime-to-\(p\) part
by a variety whose full index equals that part.
\end{proof}

\section{Why the first cohomology matters}\label{sec:example}

\begin{proposition}\label{prop:example}
For every prime \(p\equiv1,3\pmod 8\) there is a smooth projective
geometrically connected genus-two curve \(Y\) over \(k(t)\) with
\[
 H^2(Y,\OO_Y)=0,\qquad \chi(Y,\OO_Y)=-1,\qquad I(Y)=2 .
\]
In particular the second coherent vanishing alone does not imply
Theorem~\ref{th:main}. This example is independent of \(\tate\).
\end{proposition}

\begin{proof}
Let \(D,B\) be the smooth projective curves with respective equations
\[
 D:\ y^2=x^5-x,\qquad B:\ y^2=x^{p^2}-x .
\]
Both polynomials are square-free in odd characteristic. For either
exponent \(N=5,p^2\), choose \(i\in k\) with \(i^2=-1\) and set
\[
 R(x,y)=(-x,iy),\qquad S(x,y)=(1/x,iy/x^{(N+1)/2}).
\]
These formulas preserve the equation and extend to automorphisms.
The exponent \((N+1)/2\) is odd, so \(R^2=S^2\) is the hyperelliptic
involution and \(SRS^{-1}=R^{-1}\). The images on the \(x\)-line
generate a group of order four, giving the quaternion group \(G=Q_8\)
on each curve. The quotient \(B/G\) is rational, since the quotient by
the centre has field \(k(x)\) and the remaining invariants are
\(k(x^2+x^{-2})\). Over \(K=k(B)^G\simeq k(t)\) take the twist \(Y\)
of \(D\) defined by the diagonal action on \(B\times D\), equivalently
the generic fibre of \((B\times D)/G\to B/G\). This is descent along
the \(G\)-torsor at the generic point, so \(Y\) becomes \(D\) over
\(k(B)\). A degree-one divisor on \(Y\) would give a \(G\)-equivariant
rational map \(B\dashrightarrow\Pic^1(D)\), extending to a morphism
by properness.

\smallskip\noindent\emph{Every morphism \(B\to\Pic^1(D)\) is constant.}
We check this using the Cartier operator \(\mathcal C\) on regular
differentials (see \cite{AH}). For an odd-degree hyperelliptic model
\(y^2=h(x)\) use the basis \(\omega_j=x^{j-1}dx/y\) with
\(1\le j\le(\deg h-1)/2\). In computing \(\mathcal C^a\) put \(q=p^a\)
and write
\[
 \omega_j=(1/y)^q x^{j-1}h(x)^{(q-1)/2}dx .
\]
Only terms with exponent \(q i'-1\) in the polynomial contribute,
giving the \(q\)-th root of their coefficients times \(\omega_{i'}\).
For \(B\), take \(q=p^2\) and \(m_0=(q-1)/2\).
The exponents are \(m_0+j-1+(q-1)u\), \(0\le u\le m_0\).
Modulo \(q\) they are represented by \(m_0+j-1-u\) in \([0,q-2]\).
Thus \(\mathcal C^2=0\) on \(B\).

For \(D\), put \(n_0=(p-1)/2\). The exponents are
\(n_0+j-1+4u\) for \(0\le u\le n_0\). A contribution to
\(\omega_{i'}\) requires \(4u=pi'-n_0-j\). Only \(i'=1,2\) can
occur by the degree bound. The unique contributing pairs
\((i',u)\) for each column are
\[
\begin{array}{c|cc}
 & j=1 & j=2\\ \hline
 p=8h+1 &(1,h)&(2,3h)\\
 p=8h+3 &(2,3h+1)&(1,h)
\end{array}
\]
and the corresponding signed binomial coefficients are nonzero since
\(n_0<p\). Hence \(\mathcal C\) is bijective on \(D\).

The Abel map identifies regular one-forms on \(\Pic^1(D)\) with
those on \(D\). Indeed, after translation to the Jacobian all forms
are invariant. If the Abel pullback vanishes, the pullback by the
sum map \(D^2\to\Pic^2(D)\) vanishes as well, by additivity of
invariant forms. The sum map is dominant and generically separable.
It factors through the generically \'etale symmetric quotient and
\(\operatorname{Sym}^2 D\to\Pic^2(D)\), which is an isomorphism off
the canonical class. There Riemann--Roch gives \(h^0=1,h^1=0\),
and the Abel fibres form the projectivization of a rank-one bundle
by cohomology and base change. Thus pullback is injective, and both
spaces of forms have dimension two.

Invariant one-forms on an abelian variety are closed and span every
cotangent space. By naturality of Cartier on closed forms,
\(\mathcal C\) is bijective on \(\Pic^1(D)\). Pullback of every such
form to \(B\) vanishes since \(\mathcal C^2=0\) there. Hence any
morphism in question has zero differential. A nonconstant morphism
would factor through its normalized image curve. Removing the maximal
relative Frobenius factor from the resulting finite map of curves
gives a generically separable map from a Frobenius twist of \(B\)
(the kernel of the function-field differential is the subfield of
\(p\)-th powers). Its composite with the normalized image map has
nonzero generic differential, since normalization is an isomorphism
on the smooth locus of the image. Every Frobenius twist of \(B\)
has the same Cartier calculation, giving a contradiction.

\smallskip\noindent\emph{There is no fixed class in \(\Pic^1(D)\).}
Suppose a line bundle has \(G\)-invariant class. Lift \(R,S\) to
bundle automorphisms \(\widetilde R,\widetilde S\) over these maps.
Such lifts are unique up to scalar since \(D\) is projective and
connected. Initially
\(\widetilde S\widetilde R\widetilde S^{-1}=
\lambda\widetilde R^{-1}\).
Scaling \(\widetilde R\) by a square root of \(\lambda^{-1}\) makes
the relation exact. Then scale \(\widetilde S\) to make
\(\widetilde S^2=\widetilde R^2\), preserving the first relation.
Conjugating this equality by \(\widetilde S\) yields
\(\widetilde R^4=1\). These are the quaternion relations, hence the
line bundle is linearized. Hilbert 90 for \(k(D)/k(D)^G\) supplies
a nonzero invariant rational section. Its divisor is \(G\)-invariant.
There is no fixed point on \(D\), since the only fixed points of
\(x\mapsto-x\) on the line are \(0,\infty\), interchanged by inversion.
All orbits therefore have even size, and the invariant divisor has
even degree.

A constant equivariant map would give a fixed degree-one class, which
we have excluded. Thus \(Y\) has no degree-one zero-cycle, whereas its
canonical bundle has degree two and a rational meromorphic section.
This proves \(I(Y)=2\). The other assertions follow from the genus.
\end{proof}

\paragraph{Scope and provenance.}
The arithmetic input in this paper is the rational divisor assertion
for surfaces over finite fields. The formalization notes accompanying
\cite{OAI} report coverage of that assertion. No formal verification of
the arguments of this paper is claimed. The research direction was
selected by the author. OpenAI Codex was used for literature searches,
development and checking of arguments, drafting and typesetting.
The text was generated primarily by AI.

\end{document}